\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[letterpaper,textwidth=6.10in,textheight=8.68in,headheight=14pt,
            headsep=17pt,footskip=29pt,centering]{geometry}
\usepackage{enumitem,booktabs,array,xcolor}
\definecolor{linkblue}{HTML}{164B72}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
            urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={There is no natural incomplete c.e. degree},
  pdfauthor={Keshav Srinivasan},
  pdfsubject={Turing degrees, relative computable enumerability and diagonal noncomputability},
  pdfkeywords={Post's problem, degree invariance, Turing jump, DNC, Lean}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.35em,itemsep=2pt,
                    topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Cant}{2^{\N}}
\newcommand{\cone}{\mathcal C}
\newcommand{\pset}{\mathcal P}
\newcommand{\leT}{\leq_{\mathrm T}}
\newcommand{\nleT}{\nleq_{\mathrm T}}
\newcommand{\ltT}{<_{\mathrm T}}
\newcommand{\eqT}{\equiv_{\mathrm T}}
\newcommand{\neT}{\not\equiv_{\mathrm T}}
\newcommand{\DNC}{\operatorname{DNC}}
\newcommand{\av}{\mathsf{D}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\one}{\mathbf 1}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\slot}{\operatorname{slot}}
\newcommand{\code}{\operatorname{code}}
\newcommand{\freq}{\operatorname{freq}}
\newcommand{\act}{\tau}
\newcommand{\lean}[1]{{\small\texttt{#1}}}
\newcommand{\sect}[1]{\S\ref{#1}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\LARGE\bfseries\frenchspacing\@title\end{center}}
\makeatother
\title{There is no natural incomplete c.e. degree}
\author{Keshav Srinivasan}
\date{December 29, 2026}
\subjclass[2020]{Primary 03D25, 03D28. Secondary 03E15, 03D32, 03B35}
\keywords{Post's problem, Turing degrees, degree invariance, diagonal noncomputability}
\thanks{Department of Mathematical Sciences, Yeshiva University, 215 Lexington,
New York, NY 10016, USA. \textit{Email}\enspace
\href{mailto:ksrinivasan@gwu.edu}{\texttt{ksrinivasan@gwu.edu}}.}

\begin{document}

\begin{abstract}
We show that there is no natural incomplete c.e.\ degree, by showing
that there exist four computable permutations of the natural numbers
such that every c.e.\ operator solving Post's problem relative to every
oracle must fail degree invariance under at least one of these four
permutations. In particular, this gives a negative solution to Sacks's
degree-invariant Post's Problem, one of the oldest problems in
computability theory.
The proof gives a dichotomy for Borel maps $f$ for which the four
permutations preserve the degree of $X\oplus f(X)$. Under a product
measure chosen independently of $f$, either $f(X)\leT X$ almost surely
or $X\oplus f(X)$ almost surely computes a diagonally noncomputable
function relative to $X$. In the final part of the paper, we give an
end-to-end formalization in Lean of the dichotomy and its application
to Sacks's degree-invariant Post's problem.
\end{abstract}
\maketitle
\vspace{-6pt}

\section{Introduction}\label{sec:intro}

We prove that there is no natural incomplete c.e.\ degree. Sixty years
ago, in the 1966 edition of \emph{Degrees of Unsolvability}, Gerald
Sacks asked whether Post's problem has a solution whose degree depends
only on the degree of the oracle \cite[\S12, Question~1]{Sacks}.
The solution of Post's original problem was then barely a decade
old. We show that for every proposed solution of the relativized
problem, a computable renumbering of the oracle bits alone can change
the degree of the output.

Write $W_e^X$ for the domain of oracle program $e$ relative to $X$.
The Friedberg--Muchnik construction relativizes uniformly, so there
is a single index $e$ such that
\begin{equation}\label{eq:middle}
                 X\ltT W_e^X\ltT X' \qquad\text{for every } X\in\Cant .
\end{equation}
Sacks asked whether one can also have
\begin{equation}\label{eq:invariance}
          X\eqT Z \quad\Longrightarrow\quad W_e^X\eqT W_e^Z
          \qquad(X,Z\in\Cant).
\end{equation}
The answer is negative. Four fixed permutations suffice to witness
the failure of \eqref{eq:invariance}. Write
$\cone_B=\{X:B\leT X\}$, and call a set \emph{Turing cofinal} if it
meets every $\cone_B$. Here $0\in\N$.

\begin{theorem}[Four permutations]\label{thm:main}
There is a set $\pset$ of four distinct primitive recursive permutations
of $\N$ whose inverses are primitive recursive, with the following property.
For any $e$ and $B$, if $X\ltT W_e^X\ltT X'$ for every $X\in\cone_B$,
then for some $\pi\in\pset$ the set
\[
        \{X\in\cone_B: W_e^X\neT W_e^{X\circ\pi}\}
\]
is Turing cofinal.
\end{theorem}

\subsection{Post's problem and Post's program}
In 1944 Post \cite{Post} asked whether a computably enumerable set
could be undecidable and yet fail to compute the halting set. In
degree notation, is there a c.e.\ degree $\mathbf a$ with
$\mathbf 0<\mathbf a<\mathbf 0'$? These are the degrees at issue in the title.

\emph{Post's program} was to force both inequalities by a property
of the complement of a c.e.\ set $A$. For example, $A$ is \emph{simple}
if its complement is infinite but contains no infinite c.e.\ subset.
Such an $A$ is noncomputable, since otherwise its complement would
itself be c.e. Post showed that simple sets are many-one incomplete
and that hypersimple sets are truth-table incomplete. A truth-table
reduction fixes its questions before receiving any answers. The
difficulty was to defeat Turing reductions, which can use each answer
to decide what to ask next.

In 1954 Kleene and Post \cite{KP} constructed two incomparable
degrees below $\mathbf 0'$ by finite extensions. Both degrees must
lie strictly between $\mathbf 0$ and $\mathbf 0'$. The construction
left open whether any degree in this interval contains a c.e.\ set.

Muchnik \cite{Muchnik} and Friedberg \cite{Friedberg} independently
solved Post's problem in papers published in 1956 and 1957,
respectively. Their finite-injury priority method produced two
incomparable c.e.\ sets. A strategy protecting a computation could
lose its work when a higher-priority strategy enumerated a new
element, but each strategy suffered only finitely many such injuries.
Incomparability gives both strict inequalities at once. A computable
set would reduce to the other set, and a complete set would compute
it. Relative to $X$ the construction enumerates $A^X$ and $B^X$ so
that $X\oplus A^X$ and $X\oplus B^X$ are incomparable. Either join
gives \eqref{eq:middle}.

Sacks added his question in the second edition of his book
\cite{Shore}. Could one arrange for every presentation of a given
oracle degree to yield the same intermediate degree?

\subsection{Why there is no natural incomplete c.e.\ degree}
Consider the two endpoints. The halting problem makes sense relative
to every oracle $X$. Replacing $X$ by a Turing-equivalent $Z$ can
change the halting set but leaves its degree unchanged. A simulation
of $X$ by $Z$ converts halting questions relative to $X$ into halting
questions relative to $Z$, and conversely. Thus $\mathbf 0'$ relativizes
to the jump $\mathbf x\mapsto\mathbf x'$. Similarly $\mathbf 0$
relativizes to the identity.

A natural solution to Post's problem must likewise relativize to
degrees \cite[\S6]{Walsh}. The same enumeration must give a strictly
intermediate degree relative to every $X$, and that degree must depend
only on the computational power of $X$. Each requirement alone is
easy to meet. The priority construction meets the first. For the
second, fix a solution $A$ and use $X\mapsto X\oplus A$. This respects
Turing equivalence and gives the desired degree at $\varnothing$, but
at $X=A$ it gives back the input degree.

Now suppose that $\mathbf a$ were a natural incomplete c.e.\ degree.
Write $A^X$ for the relativization of its defining c.e.\ set. Counting
the information already available in the oracle, we would obtain
an operation $F$ on degrees with
\[
      F(\deg_{\mathrm T} X)=\deg_{\mathrm T}(X\oplus A^X),
      \qquad F(\mathbf 0)=\mathbf a .
\]
A single oracle program enumerates the join, say $W_e^X=X\oplus A^X$.
We have \eqref{eq:middle} since $\mathbf x<F(\mathbf x)<\mathbf x'$
for every $\mathbf x$. For any computable permutation $\pi$, a query
at $n$ to $X\circ\pi$ is a query at $\pi(n)$ to $X$, and $\pi^{-1}$
converts queries back. Consequently
\[
 \deg_{\mathrm T} W_e^{X\circ\pi}
   =F(\deg_{\mathrm T}(X\circ\pi))
   =F(\deg_{\mathrm T}X)
   =\deg_{\mathrm T} W_e^X .
\]
Theorem~\ref{thm:main} contradicts this equality. Thus there is no
natural incomplete c.e.\ degree. Moreover, the same four permutations
work for every proposed definition. For each definition, one of the
four witnesses failure above arbitrarily high degrees.

\begin{samepage}
The distinction between uniform enumeration and uniform invariance
is important here. In 1975 Lachlan \cite{Lachlan} showed that for
an index satisfying \eqref{eq:middle} there is no function taking
each pair of reduction indices witnessing $X\eqT Z$ to a pair
witnessing $W_e^X\eqT W_e^Z$ for all such $X,Z$. Sacks allowed the
witnesses to depend on the oracles themselves \cite{Marks}. We
impose no uniformity on them.\par
\end{samepage}

\subsection{A dichotomy for Borel functions}
Fix an acceptable numbering $(\Phi_e)$ of the partial oracle computable
functions with values in $\N$. A total $d\colon\N\to\N$ is \emph{diagonally
noncomputable relative to $X$}, or $\DNC(X)$, if
\[
       \Phi_e^X(e)\downarrow=m \quad\Longrightarrow\quad d(e)\ne m
       \qquad(e,m\in\N).
\]
Write $\av(X,Y)$ if $Y$ computes such a $d$. For a map $f\colon\Cant\to\Cant$
put $Y_X=X\oplus f(X)$, with $X$ on the even bits. Our symmetry
condition on $\cone_B$ is
\begin{equation}\label{eq:sym}
       Y_{X\circ\pi}\eqT Y_X
       \qquad(X\in\cone_B,\ \pi\in\pset).
\end{equation}
When $X\leT f(X)$ throughout the cone, this is equivalent
to $f(X\circ\pi)\eqT f(X)$ there.

\begin{theorem}[Diagonal noncomputability]\label{thm:dnc}
For the four permutations $\pset$ of \sect{sec:space} and every $B$,
there is a product probability measure $\mu_B$ on $\Cant$ with
$\mu_B(\cone_B)=1$ such that for every Borel $f$ satisfying
\eqref{eq:sym}, exactly one of the following holds.
\begin{enumerate}
\item $f(X)\leT X$ for $\mu_B$-almost every $X$.
\item $\av(X,Y_X)$ for $\mu_B$-almost every $X$.
\end{enumerate}
\end{theorem}

The measure is chosen before $f$. The exceptional null set may depend on
$f$, and the index computing a $\DNC(X)$ function from $Y_X$ may depend on
$X$. There is no prescribed bound on the values of that function.

\begin{corollary}[The c.e.\ dichotomy]\label{cor:ce}
Suppose $f$ is Borel, satisfies \eqref{eq:sym}, and $f(X)$ is c.e.\ in $X$
for every $X\in\cone_B$. For the same $\mu_B$, either $Y_X\eqT X$ almost
surely or $Y_X\eqT X'$ almost surely.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Corollary~\ref{cor:ce}]
Suppose that for each $\pi\in\pset$ the indicated set of failures misses
a cone $\cone_{B_\pi}$. Join $B$ and the four $B_\pi$ to obtain a base $C$.
On $\cone_C$ the map $f(X)=W_e^X$ satisfies \eqref{eq:sym}, since
$Y_X\eqT W_e^X$ there. It is Borel because each membership question
defines an open set. Corollary~\ref{cor:ce} at $C$ contradicts strict
intermediacy everywhere on $\cone_C$.
\end{proof}

Thus the same conclusion holds for any Borel choice of a set c.e.\ in
its input, even when the enumeration index varies with the input.
In \sect{sec:consequences} we also give an absolute lower bound on the
probability of failure for at least one of the four permutations.

\subsection{How the proof works}
The main difficulty in using \eqref{eq:sym} is that, given $Y_X$, we have
no indices for the reductions it promises. We arrange the bits in an
array with two row coordinates. Two permutations let us exchange any row
of the first coordinate with its complement. The other two give commuting
copies of these moves. We use the second coordinate to correct errors
when computing a long sequence of moves in the first. This yields one
oracle program for infinitely many translations, valid whenever both
endpoints belong to a single large set.

The translations turn one oracle $Y_X$ into a way of estimating the
probabilities of \emph{all} clopen tests on $Y_X$ to a fixed accuracy.
The converse is crucial. If an auxiliary oracle can make even coarser
estimates, it can help reconstruct $Y_X$ from $X$ on a set of positive
measure. When $Y_X\nleT X$ almost surely, Fubini's theorem then separates
the information in the distribution of $Y_X$ from that in the distribution
of $X$.

We choose the latter distribution by a fixed point argument. Its parameters
bound the probabilities of the possible values of $\Phi_e^X(e)$ for every
$e$. If too much of that probability were concentrated near every initial
segment of the estimates, a finite packing argument would recover the
coarser estimates from those parameters alone. Consequently $Y_X$ can
find an initial segment whose code is unlikely to be the diagonal value.
The error probabilities have sum less than one. This gives diagonal
noncomputability on a set of positive measure, and a zero--one law
finishes the proof of Theorem~\ref{thm:dnc}.

\section{The four permutations and the input distribution}\label{sec:space}
\subsection{Coordinates}
Put $\Omega=\Z\times\N$. Identify $\N$ with $\Omega\times\Omega\times\N$,
writing a bit position as $(u,v,k)$. We call the two copies of $\Omega$
the \emph{tracks} and call $k$ the \emph{column}. Row $i$ of a track
is $\{i\}\times\N$. To specify the permutations completely, use
\[
 \iota(r)=
 \begin{cases}2r&r\ge0,\\-2r-1&r<0,\end{cases}
 \qquad
 \pair{a}{b}=
 \begin{cases}b^2+a&a<b,\\a^2+a+b&a\ge b.\end{cases}
\]
For $u=(r,m)$ let $[u]=\pair{\iota(r)}{m}$. The position $(u,v,k)$
has code $\pair{[u]}{\pair{[v]}{k}}$. The pairing and its projections
are primitive recursive, as is seen by locating the interval
$[t^2,(t+1)^2)$ containing the code.

On $\Omega$ let $a(r,m)=(r+1,m)$ and let $b$ be the involution
specified by the disjoint transpositions
\begin{equation}\label{eq:swap}
       (0,\pair{h}{m})\quad\longleftrightarrow\quad
                    (\iota^{-1}(h+1),m) \qquad(h,m\in\N).
\end{equation}
Thus $b$ exchanges row zero with its entire complement.
The four members of $\pset$ send $(u,v,k)$, respectively, to
\begin{equation}\label{eq:four}
 (a^{-1}u,v,k),\qquad(bu,v,k),\qquad
 (u,a^{-1}v,k),\qquad(u,bv,k).
\end{equation}
These permutations and their inverses are primitive recursive. Their
values at $((2,0),(2,0),0)$ distinguish them.

For a permutation $g$ of $\Omega$ write
\[
 (T_g X)(u,v,k)=X(g^{-1}u,v,k),\qquad
 (S_g X)(u,v,k)=X(u,g^{-1}v,k).
\]
Thus \eqref{eq:four} acts by $T_a,T_b,S_a,S_b$ under the convention
$X\mapsto X\circ\pi$. Every $T_g$ commutes with every $S_h$.
For $i\ge0$ set
\[
 b_i=a^iba^{-i},\qquad T_i=T_{b_i},\qquad S_i=S_{b_i}.
\]
These are row exchanges at $i$. Each is an involution represented by
a word of length $2i+1$ in the generators and their inverses.
All such words preserve the input degree. Hence \eqref{eq:sym} extends
to inverse letters by applying it at their images, and then to all words
by transitivity.

\subsection{Two invariant events}
The events in Theorem~\ref{thm:dnc} are
\[
 E_0=\{X:Y_X\leT X\},\qquad E_1=\{X:\av(X,Y_X)\}.
\]
They are Borel. Indeed, convergence with a specified value is witnessed
by finitely many oracle answers. For a fixed program one expresses
totality, correctness of every bit, or avoidance of every convergent
diagonal computation by countably many Borel conditions. One then takes
the union over program indices. The same reasoning gives Borelness of
Turing reducibility and of $\cone_B$.

The relation $\av(X,Y)$ is equivalent to the assertion that for each
partial $X$-computable $q$ there is a total $d\leT Y$ disagreeing with
$q$ on its domain. In one direction take $q(e)=\Phi_e^X(e)$. In the other,
given $q$, compute from $n$ an index $j(n)$ of a program ignoring its
input and computing $q(n)$ with oracle $X$. If $d$ is $\DNC(X)$, then
$d\circ j$ avoids $q$. This characterization is independent of the
acceptable numbering and depends only on the degrees of $X$ and $Y$.
Thus \eqref{eq:sym} makes both events invariant under all the words
on the cone. They are disjoint, since an $X$-computable total function
agrees with the diagonal at an index for itself.

\subsection{A product measure controlling diagonal computations}
Fix an effective list $(C_j)_{j\in\N}$ of clopen subsets of $\Cant$,
using codes for finite unions of cylinders. We can compute codes for
Boolean combinations and for tests given by finite decision trees.
Under the product measure $\nu_p$, for $p\in[0,1]^\N$, all bits are
independent and
\[
              \nu_p\{X:X(u,v,k)=1\}=p_k .
\]
Every track permutation preserves $\nu_p$. Each clopen probability
$\nu_p(C_j)$ is a polynomial in finitely many entries of $p$.
Write $\slot(i,j)=2\pair{i}{j}+1$.

\begin{lemma}[Fixed point]\label{lem:fixed}
For each $B$ there exists $p$ with
$p_{2k}=B(k)$ and $p_{\slot(0,j)}=\nu_p(C_j)$ for all $k,j$, such that
the weights $M_e(m)=p_{\slot(e+1,m)}$ satisfy
\begin{equation}\label{eq:major}
    \nu_p\{X:\Phi_e^X(e)\downarrow=m\}\le M_e(m),
          \qquad \sum_{m\ge0}M_e(m)\le1 .
\end{equation}
\end{lemma}

\begin{proof}
Let $H_{e,m,s}$ be the clopen event that the computation in
\eqref{eq:major} returns $m$ within $s$ steps using only bits below $s$.
For fixed $s$, map $q\in[0,1]^\N$ to the sequence with entries
\[
  2k\mapsto B(k),\qquad \slot(0,j)\mapsto\nu_q(C_j),\qquad
  \slot(e+1,m)\mapsto\nu_q(H_{e,m,s}).
\]
This map is continuous. It has a fixed point $p^{(s)}$ by Brouwer's
theorem and compactness. Indeed, set the tail to zero and solve the
first $l$ equations on the $l$-cube. A subsequential limit as $l$ tends
to infinity solves every equation.

Pass to a convergent subsequence of the $p^{(s)}$ with limit $p$.
The even and clopen equations persist by continuity. For fixed $e$,
the events $H_{e,m,s}$ are disjoint as $m$ varies, so every finite
subsum of the weights is at most one, also in the limit.
For each fixed $t$ and $s\ge t$,
\[
  p^{(s)}_{\slot(e+1,m)}
      =\nu_{p^{(s)}}(H_{e,m,s})\ge \nu_{p^{(s)}}(H_{e,m,t}).
\]
Take the subsequential limit first and then let $t$ increase. This gives
the inequality in \eqref{eq:major} using only continuity of the bounded
tests.
\end{proof}

Fix such a $p$ for the rest of the argument and write $\mu=\mu_B=\nu_p$.
A \emph{name} for $p$ gives a rational within $2^{-r}$ of $p_k$ on
input $(k,r)$. The clopen equations in Lemma~\ref{lem:fixed} allow a
name to answer arbitrary clopen probability queries to any desired
precision.

\begin{lemma}\label{lem:name}
Almost every $X$ computes $B$ and a name for $p$.
\end{lemma}
\begin{proof}
Read one bit in column $2k$ for each $k$. These countably many answers
are simultaneously correct almost surely. For an integer $L\ge0$,
estimate $p_k$ by averaging $2^{L+k+3r}$ distinct bits in column $k$
in a fixed computable order. The variance is at most
$2^{-L-k-3r}/4$. Chebyshev's inequality bounds the probability of error
greater than $2^{-r}$ by $2^{-L-k-r}/4$. Summing over $k,r$ gives
at most $2^{-L}$. The event that every $L$ fails is null, so one
integer stored in the program suffices. Its value may depend on $X$.
\end{proof}

\section{Averaging over row exchanges}\label{sec:var}

The samples $T_iX$ are computed from the same $X$. In place of an
independence assumption, we use a variance estimate uniform in the
event being sampled. It applies even to the deterministic columns used
to code $B$.

\begin{lemma}[Row variance]\label{lem:var}
Let $P_i=T_i$ for all $i$, or $P_i=S_i$ for all $i$. For a Borel set
$E$ of measure $q$ and $d\ge1$,
\begin{equation}\label{eq:var}
 \int\left|\frac1d\sum_{i<d}\one_E(P_iX)-q\right|^2\,d\mu(X)
                    \le \frac4d q(1-q).
\end{equation}
\end{lemma}

\begin{proof}
First let $E$ be clopen. For a finite set $A$ of bit positions define
\[
 \chi_A(X)=\prod_{j\in A}(X(j)-p_{k(j)}),\qquad
 h_A=\int\chi_A^2\,d\mu ,
\]
where $k(j)$ is the column of $j$. Distinct products are orthogonal,
since a position in their symmetric difference contributes a centered
factor independent of all the other factors. Expanding cylinder
indicators shows that these products span the finite-coordinate
functions. Some $h_A$ may vanish.

Write $F=\one_E-q=\sum_A c_A\chi_A$ and
$G=\sum_{i<d}F\circ P_i=\sum_A b_A\chi_A$, with finite sums and
$c_\varnothing=b_\varnothing=0$. If $\sigma_i$ is the coordinate
involution inducing $P_i$, then $\chi_A\circ P_i=\chi_{\sigma_i A}$
and $h_{\sigma_i A}=h_A$. Taking the inner product of $G$ with its
defining sum gives
\begin{equation}\label{eq:expand}
 \|G\|_2^2=\sum_{i<d}\sum_{A\ne\varnothing} c_A b_{\sigma_i A} h_A .
\end{equation}

For $A\ne\varnothing$ let $r_i(A)$ be the fraction of $A$ in row $i$
on the moving track. The two facts we need are
\[
        \sum_{i<d}r_i(A)\le1,\qquad r_i(\sigma_i A)=1-r_i(A).
\]
For a summand of \eqref{eq:expand} put $u=c_A$, $v=b_{\sigma_i A}$
and $r=r_i(A)$. Splitting $uv$ according to the two parts of $A$ gives
\[
  uv\le r\left(du^2+\frac{v^2}{4d}\right)
           +(1-r)\left(u^2+\frac{v^2}{4}\right).
\]
After multiplication by $h_A$ and summation, the $u^2$ terms contribute
at most $2d\|F\|_2^2$. Reindex the $v^2$ terms by $C=\sigma_i A$.
The coefficient of $b_C^2h_C$ is
\[
     \sum_{i<d}\left(\frac{1-r_i(C)}{4d}+\frac{r_i(C)}4\right)
       \le\frac12 .
\]
Thus $\|G\|_2^2\le 2d\|F\|_2^2+\|G\|_2^2/2$, proving \eqref{eq:var}.
The proof never divides by $h_A$. Approximation by clopens in measure
gives the general case, since composition with $P_i$ preserves the
$L^2$ norm.
\end{proof}

We use three consequences. First, if $E$ is invariant modulo null
sets under every $T_i$, then $q(1-q)\le4q(1-q)/d$. Taking $d>4$ gives
$q\in\{0,1\}$. By Lemma~\ref{lem:name}, under \eqref{eq:sym} this
applies to $E_0$ and $E_1$.

Second, put $D=4096$ and define
\[
      \mathcal M_t(E)=\{X:\#\{i<D:S_iX\in E\}\ge t\}.
\]
If $\mu(E)=q\le 1/16$, then $512$ hits imply deviation at least $1/16$.
Applying \eqref{eq:var} gives
\begin{equation}\label{eq:contract}
             \mu(\mathcal M_{512}(E))\le \frac{4\cdot16^2}{4096}q\le q/4 .
\end{equation}

Third, set $d_j=2^{j+40}$ and
$\freq_j(E,X)=d_j^{-1}\sum_{i<d_j}\one_E(T_iX)$. For any fixed
sequence of Borel sets $(A_j)$,
\begin{equation}\label{eq:sample}
 \mu\{X:\exists j\ \big|\freq_j(A_j,X)-\mu(A_j)\big|
                         \ge10^{-4}\}\le 1/4096 .
\end{equation}
Indeed, the variance at $j$ is at most $1/d_j$, so the exceptional
probability there is at most $10^8/d_j\le2^{-j-13}$.

\section{One program for all row exchanges}\label{sec:translate}

We now turn pointwise Turing equivalences into a single procedure on
a set of large measure. The use of a finite table and a recursive
majority adapts an argument of Steifer \cite[\S3]{Steifer}. Here the
two tracks let us translate in both directions, and inserting identity
steps will give one exceptional set for infinitely many words.

A program computing a real answers its bit queries. In a composition
of programs, a query to a partial intermediate real waits for that bit
to be computed. A \emph{translator} will mean an oracle program $L$
and a Borel set $K$ such that
\begin{equation}\label{eq:translate}
  \mu(K^c)<10^{-5},\qquad
  X,T_iX\in K\ \Longrightarrow\ L_i^{Y_X}=Y_{T_iX}\quad(i\in\N),
\end{equation}
where $L_i$ denotes $L$ with parameter $i$. Its inputs are
$i$ and a bit query, with oracle $Y_X$.

Let $\mathcal A=\{\mathrm{id},T_a,T_{a^{-1}},T_b\}$ and
$\eta=2^{-20}$. Only a finite list of equivalences is needed to
construct the translator.

\begin{lemma}[Translation]\label{lem:translate}
Suppose $f$ is Borel and, outside a set of measure strictly less
than $\eta$, we have
\begin{equation}\label{eq:finite}
  Y_X\eqT Y_{S_i s X}\qquad (i<D,\ s\in\mathcal A).
\end{equation}
Then there is a translator satisfying \eqref{eq:translate}. In
particular this holds under \eqref{eq:sym}.
\end{lemma}

\begin{proof}
\emph{A finite table.}
At each $X$ satisfying \eqref{eq:finite} there is a tuple of program
indices performing all of the translations
\begin{equation}\label{eq:tuple}
  Q_{s,i}\colon Y_X\longmapsto Y_{S_i s X},\qquad
  R_i\colon Y_{S_i X}\longmapsto Y_X .
\end{equation}
The reverse indices exist by taking $s=\mathrm{id}$. For each tuple
its correctness set is Borel, since correctness on every bit is a
countable intersection of Borel conditions. A finite list of tuples
therefore covers a set of measure greater than $1-\eta$. Partition
this union according to the first correct tuple. Approximate the
finitely many cells by clopens with total error smaller than the
remaining margin, breaking ties by the order of the list and using
a default elsewhere. The resulting finite table chooses a correct
tuple outside a Borel set $U$ with $\mu(U)<\eta$.

The forward program reads $X$ from the even bits of its oracle to
make this lookup. The reverse program gets $S_iX$ on its even bits
and first applies $S_i$ again. Thus both lookups consult the table
at $X$. From now on $Q_{s,i}$ and $R_i$ include their lookup steps.

\medskip
\noindent\emph{Translation along a word.}
For a word $w$ in $\mathcal A$ let $\act_w$ act in reading order, so
$\act_{sw}=\act_w\circ s$ and $\act_\varnothing=\mathrm{id}$. Define
a program $L_w$ with intended output $Y_{\act_w X}$ from $Y_X$.
For the empty word copy the oracle. For $sw$ run the $D$ branches
\[
 Y_X \ \xrightarrow{\ Q_{s,i}\ }\ Y_{S_i s X}
       \ \xrightarrow{\ L_w\ }\ Y_{S_i\act_{sw}X}
       \ \xrightarrow{\ R_i\ }\ Y_{\act_{sw}X}
              \qquad(i<D).
\]
The middle target uses commutation of the two tracks. On each bit
run the branches in parallel and return the first bit receiving
strictly more than $D/2$ votes. A divergent branch contributes no
vote. This is an effective recursion on finite words.

Define Borel sets containing all possible failures by
\[
 F_\varnothing=\varnothing,\qquad
 F_{sw}=U\cup\act_{sw}^{-1}U\cup s^{-1}\mathcal M_{2048}(F_w).
\]
Indeed, away from the two endpoint exceptions, the displayed
translations succeed on every branch with $S_i s X\notin F_w$.
Off $F_{sw}$ these branches form a strict majority correct on every
bit. By induction, $\mu(F_w)\le4\eta$ for all $w$. In the induction
step \eqref{eq:contract} bounds the last term by $\mu(F_w)/4$, and
the two endpoints cost at most $2\eta$.

\medskip
\noindent\emph{A common set of endpoints.}
The preceding estimate does not sum over all row exchanges. Enlarge
the table exception by setting
\[
 H_0=U,\qquad H_{l+1}=U\cup \mathcal M_{512}(H_l),\qquad H=\bigcup_l H_l .
\]
The sets increase, and \eqref{eq:contract} gives
$\mu(H_l)\le4\eta/3$ inductively. Thus $\mu(H)\le4\eta/3$ and
$\mathcal M_{512}(H)\subseteq H$, since any $512$ hits already occur at a
common finite stage.

Let $G_w=F_w\setminus(H\cup\act_w^{-1}H)$. Prepending an identity
letter $1$ leaves the action unchanged but introduces another vote.
We claim that
\begin{equation}\label{eq:pad}
             G_{1w}\subseteq \mathcal M_{512}(G_w).
\end{equation}
For $X\in G_{1w}$ both $X$ and $\act_w X$ are outside $H$. At least
$2048$ of the $S_iX$ lie in $F_w$. Fewer than $512$ lie in $H$,
and fewer than $512$ have $\act_w S_iX=S_i\act_w X$ in $H$.
This proves \eqref{eq:pad}. In particular
$\mu(G_{1w})\le\mu(G_w)/4$.

Choose effectively a word $w_i$ for $T_i$. Use the program for
$1^{i+1}w_i$ as $L_i$, and let $K$ be the complement of
$H\cup\bigcup_i G_{1^{i+1}w_i}$. Then
\[
  \mu(K^c)\le\frac{4\eta}{3}+\sum_{i\ge0}4\eta\,4^{-i-1}
              =\frac{8\eta}{3}<10^{-5}.
\]
If $X,T_iX\in K$, a failure would put $X$ in the discarded
$G_{1^{i+1}w_i}$. This proves \eqref{eq:translate}.
\end{proof}

\section{Estimating the distribution of the joined output}\label{sec:estimate}

In \S\S\ref{sec:estimate}--\ref{sec:pack} we assume only that $f$ is Borel and that a
translator $(L,K)$ as in \eqref{eq:translate} exists. We keep the input
measure $\mu$ of Lemma~\ref{lem:fixed}. Write
\[
     A_j=\{X:Y_X\in C_j\},\qquad \rho_j=\mu(A_j),\qquad
     \alpha_j=\text{a nearest integer to }1000\rho_j,
\]
with ties rounded down. The sequence $(\rho_j)$ gives the probabilities
of all clopen tests on the pair $(X,f(X))$, since $Y_X$ interleaves the
two reals. It also gives the clopen probabilities for $(X,Y_X)$ by pulling
a test back under $Y\mapsto(\operatorname{evens}(Y),Y)$. Both operations
on test codes are effective.

Let $\mathcal D=\{0,\ldots,1000\}$. We need two precisions. From $Y_X$ we will
approximate every digit of $\alpha$ within one unit on a large set
of inputs. For the converse, even an error of six units will suffice.

\begin{lemma}[Estimation]\label{lem:estimate}
On a Borel set $G$ of measure greater than $0.99$, a single program
computes from $Y_X$ a sequence $z\in\mathcal D^\N$ with
$|z_j-\alpha_j|\le1$ for every~$j$.
\end{lemma}

\begin{proof}
Discard $K^c$ and the exceptional sets in \eqref{eq:sample} for the
three sequences $K^c$ (constant), $A_j$, and $A_j^c$. The discarded
measure is less than $10^{-5}+3/4096$, so the remaining set $G$ has
the required measure.

On input $j$ run $L_i^{Y_X}$ for $i<d_j$ and test the results for
membership in $C_j$. Use a finite decision tree for the test, recording
an answer only when the required bits have been supplied. Let $u_s,v_s$
be the fractions of the \emph{entire} list that have answered yes and
no, respectively, by stage $s$. They increase to limits $u,v$. For
$X\in G$, fewer than a fraction $10^{-5}+10^{-4}$ of the $T_iX$ are
outside $K$. Every other test finishes with the correct answer.
Including the sampling errors for $A_j$ and $A_j^c$ gives
\[
             |u-\rho_j|<0.0003,\qquad |v-(1-\rho_j)|<0.0003 .
\]

Search for a stage $s$ and $b\in\mathcal D$ such that
\begin{equation}\label{eq:digit}
          b<1000u_s+0.8,\qquad 1000-b<1000v_s+0.8 .
\end{equation}
The digit $\alpha_j$ eventually passes both tests because
$|\alpha_j-1000\rho_j|\le0.5$. Every digit passing at any stage is
within $1.1$ of $1000\rho_j$, using $u_s\le u$ and $v_s\le v$.
Its distance from $\alpha_j$ is therefore less than $1.6$ and hence
at most one. Return the first passing digit, with a fixed tie rule.
This procedure never has to recognize a divergent computation.
\end{proof}

\section{Reconstruction from coarse estimates}\label{sec:reconstruct}

Say that an oracle $A$ \emph{estimates the joint distribution} if it
computes rationals $r_j$ with $|r_j-\rho_j|\le0.01$ for all $j$.
The next lemma explains why this is a strong requirement. An estimate
for each clopen probability lets us search for finite predictions of
$f$. A prediction at $T_iX$ can be transported back to $X$ by the
same row exchange. A vote over $i$ then recovers $f(X)$.

\begin{lemma}[Reconstruction]\label{lem:reconstruct}
If $A$ estimates the joint distribution, then
\[
                \mu\{X:Y_X\leT A\oplus X\}>0 .
\]
\end{lemma}

\begin{proof}
\emph{Choosing predictions using $A$ alone.}
Round $n$ aims to recover the first $n+1$ bits
of $f(X)$. A candidate consists of a natural number $m$ and a finite table
$V\colon\Cant\to 2^m$ constant on cylinders of some common length.
For each $i<d_n$ consider the event $P_{n,i}(m,V)$ of inputs $Z$ satisfying
both of the following conditions.
\begin{enumerate}
\item $V(Z)=f(Z)\res m$.
\item With oracle $Y_Z$, the program $L_i$ returns all the bits at
positions $2j+1$, $j\le n$, within $m$ steps per computation and with
all oracle queries below $2m$.
\end{enumerate}
This is an effectively specified clopen test \emph{on $Y_Z$}.
The first condition compares the table applied to the even bits with
the first $m$ odd bits. The second is a bounded computation. Thus $A$
can estimate the probability of the conjunction even though $f$ is
only Borel.

For each fixed $i$, as $m$ increases the probability of the second
condition has limit at least $1-2\mu(K^c)$, by \eqref{eq:translate}
and measure preservation. The list is finite, so one $m$ makes each
of these probabilities greater than $0.995$. For this $m$ approximate
the finite Borel partition according to $f(Z)\res m$ by a clopen table
with error less than $0.001$. The resulting pair has
$\mu(P_{n,i}(m,V))>0.99$ for every $i<d_n$.

Search using $A$ for a pair whose estimated probabilities are all
greater than $0.98$. The preceding pair ensures termination. The
chosen pair $(m_n,V_n)$ satisfies
\begin{equation}\label{eq:plan}
          \mu(P_{n,i})>0.97\qquad (i<d_n),
     \qquad P_{n,i}=P_{n,i}(m_n,V_n).
\end{equation}
In particular, the entire sequence of choices has been fixed before
varying $X$.

\medskip
\noindent\emph{Ruling out incorrect majorities.}
With $A\oplus X$ run round $n$ as follows. For each $i<d_n$ put
$Z=T_iX$. Simulate the computations in (ii) using the true even
bits of $Y_Z$ and the predictions $V_n(Z)$ for its first $m_n$ odd
bits. Abstain if a bound is exceeded. Otherwise cast the resulting
votes on the bits $j\le n$. Accept an answer to a bit only with a
strict majority of the full $d_n$ votes.

The common set of inputs at which a prediction may be unusable is
\[
         U_n=K^c\cup\{Z:V_n(Z)\ne f(Z)\res m_n\}.
\]
By \eqref{eq:plan} with $i=0$, $\mu(U_n)<0.031$. Apply
\eqref{eq:sample} to this fixed sequence. Outside a set of measure at
most $1/4096$, the fraction of $i<d_n$ with $T_iX\in U_n$ is less than
$1/16$ in \emph{every} round. If also $X\in K$, then whenever
$Z=T_iX\notin U_n$, every vote cast is correct. Indeed the relevant
oracle bits are true, and $L_i^{Y_Z}=Y_X$ since $T_iZ=X$.
Consequently no accepted answer can be wrong.

\medskip
\noindent\emph{Obtaining enough votes.}
Let
\[
  h_n(X)=\frac1{d_n}\sum_{i<d_n}\one_{P_{n,i}}(T_iX),
       \qquad R_n=\{X:h_n(X)>3/4\}.
\]
The events $P_{n,i}$ vary with $i$, so here we use only the mean.
By \eqref{eq:plan} and measure preservation,
\[
       0.97<\int h_n\,d\mu\le\frac34+\frac14\mu(R_n).
\]
Thus $\mu(R_n)>0.88$ and $\mu(\limsup_n R_n)\ge0.88$, by considering
the decreasing sequence of tail unions. After removing $K^c$ and the
preceding sampling exception, a set of positive measure remains.
For $X$ in this set, in each round with $X\in R_n$ more than three
quarters of the list cast votes on every requested bit. Fewer than
one sixteenth of the list can vote incorrectly. This yields a correct
majority in infinitely many rounds. To recover bit $j$ run rounds
$n\ge j$ until a majority for $j$ appears. The same procedure works
for every $j$, proving the lemma.
\end{proof}

\begin{lemma}[Separation of the two distributions]\label{lem:hard}
If $\mu(E_0)=0$, there is an oracle $A$ which computes a name for
$p$ but does not estimate the joint distribution.
\end{lemma}

\begin{proof}
Fix $X$ computing a name for $p$ with $Y_X\nleT X$. We claim that
\begin{equation}\label{eq:slice}
             \mu\{A:Y_X\leT A\oplus X\}=0 .
\end{equation}
Otherwise a single oracle program $\Psi$ computes $Y_X$ from
$A\oplus X$ on a set $V$ of $A$'s of positive measure. Choose a clopen
$C$ such that $\mu(C\cap V)>\mu(C)/2$, for example by approximating
$V$ with symmetric difference less than $\mu(V)/4$.

With the code of $C$ stored in the program, $X$ alone can recover
$Y_X(j)$. For each bit $b$ search for a stage $s$ such that
\[
       \mu\{A\in C:\Psi_s^{A\oplus X}(j)\downarrow=b\}>\mu(C)/2 .
\]
Use time and use bounds $s$. Each set on the left has a clopen code
computable from $X,j,b,s$. The name for $p$ semidecides the strict
inequality. The correct bit eventually passes by continuity from
below, and the two answers cannot both pass. This contradicts
$Y_X\nleT X$ and proves \eqref{eq:slice}.

By Lemma~\ref{lem:name} and the hypothesis, \eqref{eq:slice} holds
for almost every $X$. The relation $Y_X\leT A\oplus X$ is Borel in
$(X,A)$. Fubini's theorem gives, for almost every $A$,
$\mu\{X:Y_X\leT A\oplus X\}=0$. Choose such an $A$ computing a name
for $p$, again by Lemma~\ref{lem:name}. Lemma~\ref{lem:reconstruct}
excludes estimates of the joint distribution from this $A$.
\end{proof}

\section{Finite packing and diagonal avoidance}\label{sec:pack}

We now assume $\mu(E_0)=0$. The sequence $\alpha$ of rounded
probabilities is fixed. With probability greater than $0.99$, $Y_X$ computes an approximation $z$
to $\alpha$ by Lemma~\ref{lem:estimate}, while the oracle of
Lemma~\ref{lem:hard} cannot even approximate $\alpha$ within six
units in every coordinate. We use this gap to choose a finite word
depending on $e$ and the sample.

Fix an injective computable coding $w\mapsto\code(w)$ of all finite
words over $\mathcal D$, with different lengths receiving different
codes. For $w\in\mathcal D^n$ let
\[
     B_r(w)=\{v\in\mathcal D^n:\max_{j<n}|v_j-w_j|\le r\}.
\]
For $e\in\N$, $n\ge1$, and $F\subseteq\mathcal D^n$ set
\[
 \lambda_e(F)=\sum_{w\in F}M_e(\code(w)),\qquad
 c_{e,n}=2^{-n}+\lambda_e(\mathcal D^n),\qquad
 \varepsilon_e=2^{-e-4}.
\]
The term $2^{-n}$ ensures $c_{e,n}>0$ even when all weights at that
length vanish. By \eqref{eq:major},
\begin{equation}\label{eq:budget}
 \sum_{n\ge1}c_{e,n}\le2,\qquad
 \mu\{X:\Phi_e^X(e)\in\code[F]\}\le\lambda_e(F),
\end{equation}
where $\code[F]$ is the set of codes of words in $F$, and membership
of a computation in a set entails convergence.

Fix $e$ temporarily. Call $w\in\mathcal D^n$ \emph{heavy} if
$\lambda_e(B_3(w))\ge\varepsilon_e c_{e,n}$, and \emph{light}
otherwise. Lightness is semidecidable from any name for $p$, since
it is a strict inequality between finite sums of named reals.

\begin{lemma}[Finite packing]\label{lem:packing}
There is an $\ell\ge0$ such that for each $j$ there is an
$n\ge\max\{\ell,j+1\}$ for which every heavy $w\in\mathcal D^n$
extending $\alpha\res\ell$ satisfies $|w_j-\alpha_j|\le6$.
\end{lemma}

\begin{proof}
At a fixed length $n$, any family of heavy words at pairwise
distance greater than six in the sup norm has cardinality at most
$1/\varepsilon_e$. Their radius-three balls are disjoint, and each
has weight at least $\varepsilon_e c_{e,n}$ out of a total of at most
$c_{e,n}$.

Suppose the conclusion fails. Starting with $\ell_0=0$, choose $j_t$
so that at \emph{every} length $n\ge\max\{\ell_t,j_t+1\}$ there is a heavy
word extending $\alpha\res\ell_t$ whose digit at $j_t$ differs from
$\alpha_{j_t}$ by more than six. Put
$\ell_{t+1}=\max\{\ell_t,j_t\}+1$. Repeat this $k$ times, with
$k>1/\varepsilon_e$. Now take one common length $n\ge\ell_k$ and
choose the $k$ promised words at that length. For $t<u<k$, word $u$ agrees with $\alpha$ at $j_t$, while word $t$
differs there by more than six. This contradicts the packing bound.
\end{proof}

\begin{lemma}[A light prefix]\label{lem:light}
For every $e$ some $n\ge1$ satisfies
\[
             \lambda_e(B_3(\alpha\res n))<\varepsilon_e c_{e,n}.
\]
\end{lemma}

\begin{proof}
Suppose instead that every nonempty prefix of $\alpha$ is heavy
for a particular $e$. Fix $\ell$ as in Lemma~\ref{lem:packing} and store
$e,\ell,\alpha\res\ell$ as finite constants. From the oracle $A$ of
Lemma~\ref{lem:hard} we can now estimate the joint distribution.

On input $j$, search in parallel over $n\ge\max\{\ell,j+1\}$ and
$b\in\mathcal D$. For each pair, wait for certificates of lightness
for all words $w\in\mathcal D^n$ extending $\alpha\res\ell$ with
$|w_j-b|>6$. There are only finitely many certificates required
per pair. The packing lemma guarantees success for some $n$ with
$b=\alpha_j$. Conversely, every successful pair has $|b-\alpha_j|\le6$,
because the true prefix $\alpha\res n$ is heavy. Thus the first
success yields
\[
              |b/1000-\rho_j|\le 6.5/1000<0.01 .
\]
This contradicts the choice of $A$.
\end{proof}

\begin{proposition}[Positive probability of avoidance]\label{prop:positive}
If $f$ is Borel, a translator exists, and $\mu(E_0)=0$, then
$\mu(E_1)>0.74$.
\end{proposition}

\begin{proof}
Take $X$ in the set $G$ of Lemma~\ref{lem:estimate} and suppose
that $X$ computes a name for $p$. With $Y_X$ compute the sequence
$z$ from that lemma and use the even bits to compute the name.
On input $e$, dovetail the searches over $n\ge1$ for
\begin{equation}\label{eq:search}
             \lambda_e(B_2(z\res n))<\varepsilon_e c_{e,n}.
\end{equation}
Return $d(e)=\code(z\res n)$ at the first success. For every $n$,
\begin{equation}\label{eq:balls}
       B_1(\alpha\res n)\ \subseteq\ B_2(z\res n)\
                           \subseteq\ B_3(\alpha\res n).
\end{equation}
The right inclusion and Lemma~\ref{lem:light} prove termination.

The selected length can depend on $X$, which also determines the
diagonal computation. To bound agreements, define the fixed set
of lengths
\[
      I_e=\{n\ge1:\lambda_e(B_1(\alpha\res n))<\varepsilon_e c_{e,n}\}.
\]
By the left inclusion in \eqref{eq:balls}, every selected length
belongs to $I_e$. Since $z\res n\in B_1(\alpha\res n)$, an agreement
at $e$ implies that $X$ belongs to the fixed event
\[
      J_e=\bigcup_{n\in I_e}
       \{X:\Phi_e^X(e)\in\code[B_1(\alpha\res n)]\}.
\]
Thus no conditioning on the outcome of the search is needed. By
\eqref{eq:budget},
\[
    \mu(J_e)\le\sum_{n\in I_e}\varepsilon_e c_{e,n}\le2\varepsilon_e,
    \qquad
    \mu\Big(\bigcup_e J_e\Big)\le\sum_e 2^{-e-3}=\tfrac14 .
\]
Outside this union, each $X$ under consideration has a total
$\DNC(X)$ function computable from $Y_X$. Since $\mu(G)>0.99$ and
the name exists almost surely, $\mu(E_1)>0.99-0.25=0.74$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dnc}]
Choose $\mu_B$ as in Lemma~\ref{lem:fixed}. By Lemma~\ref{lem:name}
it gives full measure to $\cone_B$. Under \eqref{eq:sym} the two
events $E_0,E_1$ have measure zero or one by \sect{sec:var}. If $E_0$
is null, Lemma~\ref{lem:translate} and Proposition~\ref{prop:positive}
give $\mu(E_1)>0$, hence $\mu(E_1)=1$. The events are disjoint.
The characterization of $\av$ in \sect{sec:space} shows that the same
measure works for every acceptable numbering, even though we used one
fixed numbering to construct it.
\end{proof}

\section{The c.e. case and further consequences}\label{sec:consequences}

\subsection{Relative completeness}
We include the short settling-stage proof of the form of Arslanov's
criterion \cite{Arslanov} used here. The argument applies to each
oracle separately.

\begin{lemma}\label{lem:arslanov}
If $A$ is c.e.\ in $X$ and $\av(X,X\oplus A)$ holds, then
$X'\leT X\oplus A$.
\end{lemma}

\begin{proof}
Let $d=\Psi^{X\oplus A}$ be $\DNC(X)$, and let $(A_s)$ and $(J_s)$
be increasing $X$-computable finite approximations to $A$ and $X'$.
Put $d_s(k)=\Psi^{X\oplus A_s}(k)$, possibly undefined. With oracle
$X\oplus A$ compute a stage $t(k)$ such that
\[
                       s\ge t(k)\ \Longrightarrow\ d_s(k)=d(k).
\]
Indeed, run the true computation and then wait for $A_s$ to agree
with $A$ on every queried position of the $A$-tape. Those answers
are permanent.

Uniformly in $n$ obtain an index $j(n)$ of the following $X$-program.
On input $k$, search in parallel for an $s$ with $n\in J_s$ and
$d_s(k)$ convergent, and return the first value found. We claim
\[
                     n\in X' \quad\Longleftrightarrow\quad
                     n\in J_{t(j(n))}.
\]
If $n$ entered later, then on input $j(n)$ every eligible stage would
give the true answer $d(j(n))$, and there would be such a stage.
Hence $\Phi_{j(n)}^X(j(n))=d(j(n))$, a contradiction. This gives
the required decision procedure.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ce}]
In the first case of Theorem~\ref{thm:dnc} we have $Y_X\eqT X$ almost
surely. In the second case, at each $X$ with $\av(X,Y_X)$ we have the
implication below for \emph{every} set $A$ c.e.\ in $X$.
\begin{equation}\label{eq:upper}
           f(X)\leT X\oplus A\quad\Longrightarrow\quad X'\leT X\oplus A .
\end{equation}
Indeed $X\oplus A$ then computes $Y_X$, so Lemma~\ref{lem:arslanov}
applies. Take $A=f(X)$ on $\cone_B$ and use $X\oplus f(X)\leT X'$.
\end{proof}

\subsection{A uniform lower bound on the probability of failure}
The part of the argument preceding the zero--one law gives some
information about the size of the failure set. The estimate below is
intended only as an absolute bound.

\begin{corollary}\label{cor:quant}
Fix $B$ and the measure $\mu_B$ constructed in \sect{sec:space}.
Suppose $f$ is Borel and, for all $X\in\cone_B$, the set $f(X)$ is
c.e.\ in $X$ and satisfies $X\ltT f(X)\ltT X'$. Then
\[
          \max_{\pi\in\pset}
          \mu_B\{X:f(X\circ\pi)\neT f(X)\}>2^{-45}.
\]
\end{corollary}

\begin{proof}
For a word acting by $g$ put
$\delta(g)=\mu_B\{X:Y_{gX}\neT Y_X\}$. By measure preservation and
transitivity,
\[
       \delta(g^{-1})=\delta(g),\qquad
       \delta(gh)\le\delta(g)+\delta(h).
\]
The maximum $\delta$ over the four generators equals the maximum in
the statement, since the cone is invariant and conull, and $Y_X\eqT f(X)$
on it.

For each $i<D$, first require $Y_X\eqT Y_{S_iX}$, which fails on a
set of measure at most $(2i+1)\delta$. Next require
$Y_{S_iX}\eqT Y_{sS_iX}$ for the three nonidentity letters
$s\in\mathcal A$. This costs at most $3\delta$ in measure.
Since $sS_i=S_i s$, these requirements imply all of \eqref{eq:finite}.
Their total exceptional measure is bounded by
\[
           \sum_{i<D}(2i+4)\delta=(D^2+3D)\delta .
\]
If $\delta\le2^{-45}$, this is less than $2^{-20}=\eta$ because
$D=2^{12}$. Lemma~\ref{lem:translate} gives a translator.
Strict intermediacy makes $E_0$ null, so Proposition~\ref{prop:positive}
gives $\mu_B(E_1)>0.74$. But on $\cone_B$, Lemma~\ref{lem:arslanov}
excludes every member of $E_1$. This is a contradiction.
\end{proof}

\subsection{Full degree invariance}
The preceding results use neither determinacy nor Martin's conjecture.
We record separately what follows if invariance holds for all
Turing-equivalent inputs on a cone.

\begin{corollary}\label{cor:cone}
Suppose $f$ is Borel and $Y_X\eqT Y_Z$ whenever $X,Z\in\cone_B$ and
$X\eqT Z$. Then on a subcone either $f(X)\leT X$ everywhere or
$\av(X,Y_X)$ everywhere.
\end{corollary}
\begin{proof}
The Borel cone theorem, a consequence of Martin's Borel determinacy
theorem \cite{Martin}, says that a Turing-invariant Borel set contains
a cone or is disjoint from a cone. For completeness, let two players
alternately write bits of a real, with the first player winning for
membership in the set. By Borel determinacy one player has a winning strategy.
For any $Z$ computing that strategy, have the opponent play the bits
of $Z$. The resulting play computes $Z$ and is computable from $Z$.
Degree invariance puts the cone above the strategy on the winning side.

Apply this fact to $E_0\cap\cone_B$ and $E_1\cap\cone_B$, both globally
invariant. If neither contains a cone, a common subcone of
$\cone_B$ misses both, contradicting Theorem~\ref{thm:dnc} at its base.
\end{proof}

\begin{corollary}\label{cor:tri}
For a Borel $f$ preserving Turing equivalence on $\cone_B$, exactly one
of the following holds on a subcone.
\begin{enumerate}
\item $f$ is constant in degree.
\item $f(X)\eqT X$.
\item $X\ltT f(X)$ and $f(X)$ computes a $\DNC(X)$ function.
\end{enumerate}
\end{corollary}
\begin{proof}
Apply Borel Part~I of Martin's conjecture \cite{Srinivasan} to the
globally degree-invariant map $X\mapsto f(B\oplus X)$. Its degree
agrees with that of $f(X)$ on $\cone_B$. Unless (i) holds, we therefore
have $X\leT f(X)$ on a subcone. There $Y_X\eqT f(X)$, and
Corollary~\ref{cor:cone} gives (ii) or (iii). In the latter case
strictness follows from diagonalization. The last two cases are
incompatible, and neither can hold together with (i), since no fixed
degree bounds a cone.
\end{proof}

\section{The Lean formalization}\label{sec:lean}

The repository for the accompanying Lean~4 project \lean{FourPermutationsDNC} is
\begin{center}
\small\url{https://github.com/Keshav-Srinivasan-mathematician/sacks-post-problem}
\end{center}
The core development uses Lean~4.21.0 and mathlib v4.21.0. The two
statement files below can be read independently of the proof files.

\subsection{Statements and scope}
The module \lean{FourStatement} imports only mathlib. It represents
sets by functions from the natural numbers to Booleans, uses mathlib's
Turing reducibility on partial functions, and defines the product
measure and the interleaved join. Its predicate \lean{Avoid} is the
numbering-independent version of $\av$ in \sect{sec:space}.

In \lean{FourPageOne}, the proposition \lean{PageOne.TheoremsAB}
specifies the permutations in \eqref{eq:four}. It
includes the distinctness and primitive recursiveness assertions, the
choice of one law for each cone base, and the Borel and c.e.\
dichotomies. It explicitly quantifies over numberings with universal
evaluation relative to each oracle, coverage of the partial functions
computable in that oracle, computable specialization, and openness of
halting. The proof exhibits such a numbering and verifies that the
diagonal halting set has the degree of the jump. The principal
declaration is \lean{FourDNC.page\_one} in \lean{DncPageOne}.

The following correspondences use the namespace \lean{FourDNC}.
The numerical suffixes of some declarations refer to the earlier
numbering of the lemmas in the development.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Mathematical step & Lean declarations \\
\midrule
Lemmas \ref{lem:fixed} and \ref{lem:name} & \texttt{fixed\_parameter}, \texttt{names\_ae} \\
Lemma \ref{lem:var} and its consequences & \texttt{sample\_var}, \texttt{zero\_one}, \texttt{sample\_small} \\
Translation under \eqref{eq:sym} & \texttt{translate}, \texttt{lemma\_4\_1} \\
Estimation and reconstruction & \texttt{lemma\_6\_1}, \texttt{lemma\_6\_2\_on\_cone} \\
Lemma \ref{lem:hard} & \texttt{lemma\_7\_1\_on\_cone} \\
Lemmas \ref{lem:packing} and \ref{lem:light} & \texttt{finite\_packing}, \texttt{read\_heavy}, \texttt{lemma\_8\_1} \\
Proposition \ref{prop:positive} & \texttt{diagonal\_search}, \texttt{err\_bound}, \texttt{positive\_dnc} \\
Lemma \ref{lem:arslanov} and \eqref{eq:upper} & \texttt{arslanov}, \texttt{pointwise} \\
Four permutations and Sacks's problem & \texttt{no\_middle\_four}, \texttt{sacks\_post} \\
\bottomrule
\end{tabular*}
\end{center}

In particular, \lean{no\_middle\_four} rules out strict intermediacy
throughout a cone under the four joined-degree symmetries.
The cofinal formulation in Theorem~\ref{thm:main} adds the finite
intersection of cones in \sect{sec:intro}. The statement
\lean{four\_permutations\_dnc} includes the pointwise conclusion
\eqref{eq:upper}. The translation theorem \lean{lemma\_4\_1} assumes
\eqref{eq:sym}. The finite table construction in \lean{DncFoundation}
allows the small exceptional set in Lemma~\ref{lem:translate}.
The numerical bound of Corollary~\ref{cor:quant} is a further deduction
in this paper and has not been separately formalized.

\subsection{Reproducing the checks}
With the indicated toolchain and the supplied dependency manifest,
the core can be built and replayed from the project root as follows.
\begin{quote}
\small
\begin{verbatim}
lake exe cache get
lake build FourPermutationsDNC
lake env lean --run review/Replay.lean
\end{verbatim}
\end{quote}
The replay checks the safe, nonpartial project declarations in the
Lean kernel and tests the dependencies of the main theorems.
The accompanying logs record a successful replay of 1,768 such
declarations in the 33 core modules. They also record a separate
check by Lean4Lean of selected theorems and their dependencies, starting
from an empty environment. The reported axioms are \lean{propext},
\lean{Classical.choice} and \lean{Quot.sound}. These are proofs in
classical Lean with mathlib. The development does not formalize
syntactic derivability in a first-order calculus for ZFC.

The core has no dependency on the accompanying \lean{MartinInput}
library. Corollaries \ref{cor:cone} and \ref{cor:tri} belong to the
additional target, as \lean{cone\_checked} and
\lean{trichotomy\_checked}. They use the formalized Borel cone theorem
and, for the latter corollary, Borel Part~I. To build and replay these proofs, run
\begin{quote}
\small
\begin{verbatim}
lake build FourConsequences MartinProofs
lake env lean --run review/Replay.lean --extra
\end{verbatim}
\end{quote}

\section*{AI disclosure}
GPT-6.3 Astra was used in developing the proof and the accompanying
Lean formalization. GPT-6.3 Astra Pro was also used to organize, draft,
revise, and check the exposition and its correspondence with the Lean
formalization. The author is responsible for the mathematical content,
the references, and the decision to publish the paper and the code.
The precise scope of the formal development and its reproducibility
procedures are described in section~\ref{sec:lean}.

\end{document}